\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={A Polynomial Condition-Number Lower Bound for Pure \ensuremath{\varepsilon}-Unlearning in Smooth Strongly Convex SCO},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{A Polynomial Condition-Number Lower Bound for Pure \ensuremath{\varepsilon}-Unlearning in Smooth Strongly Convex SCO}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-20 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/pure-unlearning-smooth-sc-sco-condition-number-lower-bound}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/pure-unlearning-smooth-sc-sco-condition-number-lower-bound/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/pure-unlearning-smooth-sc-sco-condition-number-lower-bound/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We prove that the condition-number factor \(\kappa = \beta/\mu\) cannot be removed from the \(O(\kappa (L^2/\mu) B(n, m, d, \varepsilon))\) expected excess unlearning risk upper bound of Regehr, Kamath, and Lowy (arXiv:2606.01527) for pure
\(\varepsilon\)-unlearning in smooth strongly convex stochastic convex optimization (SCO), where \(B(n, m, d, \varepsilon) = 1/n + (m/n)^2 e^{-2\varepsilon/(d+2)}\). In every integer dimension \(d \ge 1\), for every \(\kappa \ge 21\),
\(L, \mu > 0\), \(K' = (\kappa - 1)/10\), \(\varepsilon = (d + 1)\ln K'\), any even \(n \ge 4K'^2\), and \(m = n/2\), an explicit radial Huber loss family on the closed Euclidean ball \(W = \bar{B}(0, L/(2\mu))\) satisfies Assumption 1 for
every Borel probability measure with exact condition number \(\kappa\) and best Lipschitz constant \(3L/4 \le L\). Every pure \(\varepsilon\)-unlearner on this family suffers expected excess unlearning risk at least
\[\adjustbox{max width=\linewidth}{$\displaystyle \alpha \ge \frac{c_2 \eta^2 L^2}{\mu K'} \ge c_0 \kappa^{d/(d+2)} \frac{L^2}{\mu} B(n, m, d, \varepsilon),$}\] with \(\eta = 1/10\), \(c_2 = 11/1{,}342{,}177{,}280\), and absolute constant \(c_0 = c_2/1000 = 11/1{,}342{,}177{,}280{,}000\)
independent of \(d\). Setting \(d = 1\) gives exponent \(\gamma = 1/3\) for every \(\kappa_0 \ge 1\). The proof combines a single-step \(e^\varepsilon\) transfer from a dry-run reference on \(n - m\) baseline points with volumetric packing
of two-regime Huber sublevel sets. A self-contained exact-rational Python script checks 361,800 finite and arithmetic assertions and rejects 14 negative controls. The main scope limitations are the existential choice of \((m, \varepsilon)\)
(\(m = n/2\) and \(\varepsilon = (d+1)\ln K'\)) and essential reliance on the \(N = n - m\) empty-request clause of Definition 2.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

Regehr, Kamath, and Lowy {[}1{]} study certified machine unlearning for smooth strongly convex stochastic convex optimization (SCO) under worst-case deletion requests and retained sample sizes. For pure \(\varepsilon\)-unlearning
(\(\delta = 0\)), their Theorem 1 achieves expected excess unlearning risk
\[\adjustbox{max width=\linewidth}{$\displaystyle O\!\left(\kappa \frac{L^2}{\mu} B(n, m, d, \varepsilon)\right), \qquad B(n, m, d, \varepsilon) := \frac{1}{n} + \left(\frac{m}{n}\right)^2 e^{-2\varepsilon/(d+2)}.$}\] Their matching lower bound (Corollary 1, via mean estimation, Theorem 2)
gives \(\Omega((L^2/\mu) B(n, m, d, \varepsilon))\), which omits the condition number \(\kappa = \beta/\mu\) and matches the upper bound only in the quadratic case \(\kappa = 1\). Section 4 of {[}1{]} leaves open whether the \(\kappa\)
factor is necessary. Earlier upper-bound and deletion-capacity analyses include Sekhari et al.~{[}2{]} and Allouah et al.~{[}3{]}.

\textbf{Contribution.} Under Assumption 1 and Definitions 1--2 of {[}1{]} (as transcribed in our problem specification), we refute the possibility of a \(\kappa\)-free pure \(\varepsilon\)-unlearning minimax rate: an explicit Huber-curved
loss family with exact condition number \(\kappa\) forces a polynomial factor \(\kappa^{d/(d+2)}\) in every dimension \(d \ge 1\), with an absolute constant \(c_0\) independent of \(d\) (\(\kappa^{1/3}\) at \(d = 1\)). The mechanism
requires genuinely non-quadratic curvature at scale \(a = L/(4(\beta - \mu))\), which is why quadratic mean-estimation constructions (\(\kappa = 1\)) cannot detect it.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

Throughout, \(|\cdot|\) denotes the Euclidean norm on \(\mathbb{R}^d\), \(B(x, r)\) the open ball, and \(\bar{B}(x, r)\) the closed ball.

\textbf{Assumption 1} (transcribed from {[}1{]}):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(W \subset \mathbb{R}^d\) is closed and convex, with finite diameter \(D\).
\item
  For every \(z \in \mathcal{Z}\), \(f(\cdot, z)\) is differentiable, \(L\)-Lipschitz, \(\mu\)-strongly convex, and \(\beta\)-smooth on \(W\), with \(\kappa := \beta/\mu\).
\item
  For every Borel probability measure \(P \in \Delta(\mathcal{Z})\), letting \(F_P(w) := \mathbb{E}_{z \sim P}[f(w, z)]\), the population minimizer \(w_P^* = \operatorname*{argmin}_{w \in W} F_P(w)\) satisfies \(\nabla F_P(w_P^*) = 0\).
\end{enumerate}

Write \(F_P^* := \min_{w \in W} F_P(w)\).

\textbf{Datasets, requests, and unlearners.} A dataset of size \(N\) is an ordered tuple \(Z = (z_1, \dots, z_N) \in \mathcal{Z}^N\). A deletion request is an index subset \(U \subseteq [N]\) with cardinality \(|U|\);
\(Z \setminus U \in \mathcal{Z}^{N - |U|}\) is the tuple of retained entries in their original order. Because every request rule used in the transfer event below leaves a constant retained tuple of baseline entries, the argument is
invariant to treating datasets as multisets or ignoring order.

An unlearner \(\tilde{A}\) is a Markov kernel: for each \((U, Z)\), \(\tilde{A}(U, Z)\) is a Borel probability measure on \(W\), and \((U, Z) \mapsto \tilde{A}(U, Z)(E)\) is measurable for every Borel set \(E \subseteq W\). This formulation
subsumes learner--unlearner pairs \((A, \bar{A})\) with stored statistics \(T(Z)\) via the composed kernel \(\tilde{A}(U, Z) := \mathrm{law}(\bar{A}(U, A(Z), T(Z)))\), since Definitions 1 and 2 depend only on the output laws
\(\tilde{A}(U, Z)\) and \(\tilde{A}(\emptyset, Z \setminus U)\).

\textbf{Definition 1 (pure \(\varepsilon\)-unlearning, \(\delta = 0\), transcribed from {[}1{]}).} \(\tilde{A}\) is \(\varepsilon\)-unlearning for up to \(m\) deletions if, for every \(Z \in \mathcal{Z}^n\), every \(U \subseteq [n]\) with
\(|U| \le m\), and every Borel set \(E \subseteq W\), \[\adjustbox{max width=\linewidth}{$\displaystyle e^{-\varepsilon}\Pr[\tilde{A}(\emptyset, Z \setminus U) \in E] \le \Pr[\tilde{A}(U, Z) \in E] \le e^{\varepsilon}\Pr[\tilde{A}(\emptyset, Z \setminus U) \in E].$}\]

\textbf{Definition 2 (expected excess unlearning risk, transcribed from {[}1{]}).} \(\tilde{A}\) has expected excess unlearning risk \(\alpha\) if, for every \(P \in \Delta(\mathcal{Z})\), every integer \(N\) with \(n - m \le N \le n\), and
every measurable request rule \(Z \mapsto U(Z) \subseteq [N]\) with \(|Z \setminus U(Z)| \ge n - m\), \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb{E}_{\tilde{A},\, Z \sim P^N}\!\left[F_P(\tilde{A}(U(Z), Z)) - F_P^*\right] \le \alpha.$}\]

\textbf{Rate function.} Define \(B(n, m, d, \varepsilon) := \frac{1}{n} + \left(\frac{m}{n}\right)^2 e^{-2\varepsilon/(d+2)}\).

\textbf{Constants and notation.} Fix
\[\adjustbox{max width=\linewidth}{$\displaystyle \eta := \frac{1}{10}, \qquad c_1 := \frac{11/20}{2048} = \frac{11}{40{,}960}, \qquad c_2 := \frac{c_1}{32{,}768} = \frac{11}{1{,}342{,}177{,}280}, \qquad c_0 := \frac{c_2}{1000} = \frac{11}{1{,}342{,}177{,}280{,}000}.$}\] For given
\(L, \mu > 0\) and \(\kappa \ge 21\), set \(\beta := \kappa\mu\), \(K' := \eta(\kappa - 1) = (\kappa - 1)/10 \ge 2\), and
\[\adjustbox{max width=\linewidth}{$\displaystyle A_0 := \frac{\eta^2 L^2}{\mu} = \frac{L^2}{100\mu}, \quad a := \frac{L}{4(\beta - \mu)}, \quad \eta' := \eta(\beta - \mu), \quad R := \frac{L}{2\mu}, \quad r_s := \frac{\eta L}{32\mu}, \quad x_0 := 3r_s e_1.$}\] These satisfy the exact
identities \[\adjustbox{max width=\linewidth}{$\displaystyle \eta' a = \frac{\eta L}{4}, \qquad \mu + \frac{L}{4a} = \beta, \qquad \frac{\eta'}{\mu} = K', \qquad \frac{L^2}{\mu} = 100 A_0, \qquad \frac{\mu r_s^2}{2} = \frac{A_0}{2048}.$}\]

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{3. Main Results}\label{main-results}

\textbf{Theorem 1 (General-dimension condition-number lower bound).} Let \(d \ge 1\) be an integer, \(L, \mu > 0\), and \(\kappa \ge 21\). Put \(\beta := \kappa\mu\), \(K' := (\kappa - 1)/10\), \(\varepsilon := (d + 1)\ln K' > 0\), let
\(n\) be any even integer with \(n \ge 4K'^2\), and let \(m := n/2\) (so \(1 \le m \le n/2\)). For the radial Huber loss family \((W, \mathcal{Z}, f)\) constructed in Section 4.1:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Assumption 1 holds with parameters \((L, \mu, \beta, D = L/\mu)\) for every \(P \in \Delta(\mathcal{Z})\). Moreover, \(\mu\) and \(\beta\) are attained, so \(\kappa = \beta/\mu\) is the family's exact condition number, and the exact best
  Lipschitz constant on \(W\) is \(3L/4 \le L\).
\item
  Every \(\tilde{A}\) that is pure \(\varepsilon\)-unlearning for up to \(m\) deletions and has expected excess unlearning risk \(\alpha\) satisfies
  \[\adjustbox{max width=\linewidth}{$\displaystyle \alpha \ge \frac{c_2 \eta^2 L^2}{\mu K'} \ge c_0 \kappa^{d/(d+2)} \frac{L^2}{\mu} B(n, m, d, \varepsilon),$}\] with \(c_0 = 11/1{,}342{,}177{,}280{,}000\) independent of \(d\).
\end{enumerate}

\textbf{Theorem 2 (One-dimensional corollary, \(\gamma = 1/3\)).} Set \(c = c_0\) and \(\gamma = 1/3\). For every \(\kappa_0 \ge 1\) and any \(L, \mu > 0\), choose \(\kappa = \max(\kappa_0, 21)\), \(d = 1\), \(K' = (\kappa - 1)/10\),
\(\varepsilon = 2\ln K'\), \(n\) the least even integer \(\ge 4K'^2\), and \(m = n/2\). Then \(\kappa \ge \kappa_0\), \(1 \le m \le n/2\), \(\varepsilon > 0\), the loss family satisfies Assumption 1 with exact condition number \(\kappa\),
and every pure \(\varepsilon\)-unlearner has expected excess unlearning risk \[\adjustbox{max width=\linewidth}{$\displaystyle \alpha \ge c_0 \kappa^{1/3} \frac{L^2}{\mu} B(n, m, 1, \varepsilon).$}\] More generally, in every fixed dimension \(d \ge 1\) the same conclusion holds with
exponent \(\gamma_d = d/(d+2)\) and the same constant \(c_0\) (e.g., \(\gamma_2 = 1/2\), \(\gamma_6 = 3/4\)).

\textbf{Computation 1 (Exact-rational verification certificate).} The self-contained standard-library script \texttt{verification/verify.py} verifies 361,800 exact \texttt{Fraction}/integer assertions covering constant identities, exponent
bookkeeping for \(d = 1, \dots, 40\), a dense rational \(\alpha\)-grid across all three proof cases (108 parameter sets, 5,379 admissible \(\alpha\), and 1,224 excluded points below target), 1-D and 2-D Huber loss properties, exact binomial
tails, an exhaustive binary request-rule census for even \(n \le 12\) (5,460 configurations), integer-power comparisons with \(B\), and a constructive 1-D packing, while rejecting all 14 negative controls.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{4.1 The Radial Huber Loss Family and Assumption 1}\label{the-radial-huber-loss-family-and-assumption-1}

For \(a > 0\), define the one-dimensional Huber function \(H_a(t) := t^2/(2a)\) for \(0 \le t \le a\) and \(H_a(t) := t - a/2\) for \(t > a\). It is \(C^1([0, \infty))\), convex, and nondecreasing, with \(H_a'(t) = \min(t/a, 1)\) and
\(H_a'(0) = 0\). Define \(h(x) := H_a(|x|)\) on \(\mathbb{R}^d\).

\textbf{Lemma 1 (Huber of the norm).} \(h\) is convex and \(C^1(\mathbb{R}^d)\) with \(\nabla h(x) = x/\max(|x|, a) = \Pi_a(x)/a\), where \(\Pi_a\) is the Euclidean projection onto \(\bar{B}(0, a)\). Hence \(|\nabla h(x)| \le 1\),
\(\nabla h\) is \((1/a)\)-Lipschitz globally on \(\mathbb{R}^d\), \(0 \le h(x) \le |x|\), and \(h(x) = |x|^2/(2a)\) on \(\bar{B}(0, a)\).

\emph{Proof.} Convexity follows from composing convex nondecreasing \(H_a\) with convex \(|\cdot|\). For \(x \neq 0\), the chain rule gives \(\nabla h(x) = H_a'(|x|) x/|x| = x/\max(|x|, a)\); near \(0\), \(h(x) = |x|^2/(2a)\) gives
\(\nabla h(0) = 0\), matching the formula. Continuity of \(x \mapsto x/\max(|x|, a)\) establishes \(C^1(\mathbb{R}^d)\). Since \(\Pi_a(x) = a x/\max(|x|, a)\) is nonexpansive, \(\nabla h\) is \((1/a)\)-Lipschitz globally without
boundary-gluing issues on \(|x| = a\). Finally, \(|\nabla h| \le 1\) and \(0 \le H_a(t) \le t\) are immediate. \(\square\)

\textbf{Construction.} Let \(W := \bar{B}(0, R) \subset \mathbb{R}^d\) with \(R = L/(2\mu)\) (so \(D = 2R = L/\mu < \infty\)). Let \(\mathcal{Z} := \{z_0\} \sqcup \{z_c : c \in W\}\), measurably identified with \(\{*\} \sqcup W\) (Borel).
For all \(w \in \mathbb{R}^d\), define \[\adjustbox{max width=\linewidth}{$\displaystyle f(w, z_0) := \frac{\mu}{2}|w|^2, \qquad f(w, z_c) := \frac{\mu}{2}|w|^2 + \frac{L}{4} h(w - c).$}\] Continuity of \((w, c) \mapsto f(w, z_c)\) makes \(f\) jointly Borel on
\(\mathbb{R}^d \times \mathcal{Z}\).

\textbf{Lemma 2 (Assumption 1, items 1--2, and exact tightness).} For every \(z \in \mathcal{Z}\), \(f(\cdot, z)\) is \(C^1(\mathbb{R}^d)\), \(\mu\)-strongly convex, \(\beta\)-smooth, and \((3L/4)\)-Lipschitz (hence \(L\)-Lipschitz) on
\(W\). Moreover, \(\mu\), \(\beta\), and \(3L/4\) are attained.

\emph{Proof.} We have \(\nabla f(w, z_c) = \mu w + (L/4)\nabla h(w - c)\). On \(W\), \(|\nabla f| \le \mu R + L/4 = 3L/4 \le L\), giving \((3L/4)\)-Lipschitzness on convex \(W\). Adding the convex function \((L/4)h(w-c)\) preserves
\(\mu\)-strong convexity. By Lemma 1 and the triangle inequality, \(|\nabla f(x, z_c) - \nabla f(y, z_c)| \le (\mu + L/(4a))|x - y| = \beta|x - y|\). For tightness: \(\nabla f(\cdot, z_0)\) is exactly \(\mu\)-Lipschitz
(\(\nabla^2 f(\cdot, z_0) = \mu I\)). For \(c = 0 \in W\), since \(\kappa \ge 21\) implies \(a \le L/(80\mu) < R\), the \textbf{open} ball \(B(0, a) \subset \mathrm{int}(W)\) is nonempty and satisfies
\(\nabla^2 f(w, z_0') = (\mu + L/(4a))I = \beta I\) for every \(w \in B(0, a)\). (On the boundary sphere \(|w - c| = a\), the Hessian is undefined in general, while the gradient remains continuous and globally \(\beta\)-Lipschitz.) Finally,
at \(w = Re_1\) and \(c = -Re_1\), \(|w - c| = 2R > a\), so \(|\nabla f(Re_1, z_{-Re_1})| = \mu R + L/4 = 3L/4\). \(\square\)

\textbf{Lemma 3 (Assumption 1, item 3, for every \(P \in \Delta(\mathcal{Z})\)).} For every Borel probability measure \(P\) on \(\mathcal{Z}\), \(F_P\) is finite, continuous, \(\mu\)-strongly convex, and differentiable on \(\mathbb{R}^d\).
Its unique minimizer over \(W\) lies in \(\bar{B}(0, L/(4\mu)) \subset \mathrm{int}(W)\) and satisfies \(\nabla F_P(w_P^*) = 0\).

\emph{Proof.} Because \(c \in W\) is bounded, on every compact \(K \subset \mathbb{R}^d\) both \(f(w, z)\) and \(|\nabla f(w, z)|\) are bounded uniformly in \(z\) (on \(W\), \(0 \le f \le \mu R^2/2 + (L/4)(2R) = 3L^2/(8\mu)\)). By dominated
convergence, \(F_P\) is finite, continuous, and differentiable on \(\mathbb{R}^d\) with \(\nabla F_P(w) = \mu w + v(w)\), where \(v(w) := (L/4)\mathbb{E}_P[\nabla h(w - c)\mathbf{1}\{z = z_c\}]\) satisfies \(|v(w)| \le L/4\). By
\(\mu\)-strong convexity on \(\mathbb{R}^d\), \(F_P\) has a unique global minimizer \(\bar{w}\) with \(\nabla F_P(\bar{w}) = 0\), i.e., \(\mu\bar{w} = -v(\bar{w})\), so \(|\bar{w}| \le L/(4\mu) < R\). Thus \(\bar{w} \in \mathrm{int}(W)\),
\(w_P^* = \bar{w}\), and \(\nabla F_P(w_P^*) = 0\). \(\square\)

\subsection{4.2 Contaminated Populations and Sublevel Sets}\label{contaminated-populations-and-sublevel-sets}

Let \(P_0 := \delta_{z_0}\), so \(F_{P_0}(w) = \mu|w|^2/2\), \(F_{P_0}^* = 0\), and \(w_{P_0}^* = 0\). For any \(u \in \mathbb{R}^d\) with \(|u| \le \eta L/(8\mu)\), set
\[\adjustbox{max width=\linewidth}{$\displaystyle c_u := u \frac{\mu + \eta'}{\eta'}, \qquad P_u := (1 - \eta)\delta_{z_0} + \eta\delta_{z_{c_u}},$}\] so \(F_{P_u}(w) = \mu|w|^2/2 + \eta(L/4) h(w - c_u)\).

\textbf{Lemma 4 (Minimizer placement).} For \(|u| \le \eta L/(8\mu)\): (a) \(|u - c_u| = \mu|u|/\eta' \le a/2\); (b) \(|c_u| \le \eta L/(4\mu) < R\), so \(c_u \in W\) and \(P_u \in \Delta(\mathcal{Z})\); and (c) \(u = w_{P_u}^*\).

\emph{Proof.} (a) \(\mu|u|/\eta' \le \eta L/(8\eta') = a/2\) since \(\eta' a = \eta L/4\). (b) \(|c_u| = |u|(1 + 1/K') \le (\eta L/(8\mu))(3/2) \le \eta L/(4\mu) = L/(40\mu) < R\) using \(K' \ge 2\). (c) On \(\bar{B}(c_u, a)\), Lemma 1
yields \(F_{P_u}(w) = \mu|w|^2/2 + \eta'|w - c_u|^2/2 =: q_u(w)\). By (a), \(u \in \bar{B}(c_u, a)\) and \(\nabla F_{P_u}(u) = \mu u + \eta'(u - c_u) = 0\). Convexity makes \(u\) the global minimizer, and \(|u| < R\) gives
\(u = w_{P_u}^*\). \(\square\)

\textbf{Lemma 5 (Sublevel-set containment).} Let \(\alpha \ge 0\), \(\rho_q := \sqrt{8\alpha/\eta'}\), \(\rho_l := 64\alpha/(\eta L)\), and \(\rho := \max(\rho_q, \rho_l)\). If \(w \in \mathbb{R}^d\) satisfies
\(F_{P_u}(w) - F_{P_u}^* \le 4\alpha\), then \(|w - u| \le \rho\).

\emph{Proof.} Set \(t := |w - u|\). If \(t \le a/2\), then \(|w - c_u| \le t + a/2 \le a\), so \(F_{P_u}(w) = q_u(w)\) and \(F_{P_u}(w) - F_{P_u}^* = (\mu + \eta')t^2/2 \ge \eta' t^2/2\). Thus \(4\alpha \ge \eta' t^2/2\), giving
\(t \le \rho_q\). If \(t > a/2\), let \(e := (w - u)/t\) and \(\phi(s) := F_{P_u}(u + se) - F_{P_u}^*\). Since \(\phi\) is convex with \(\phi(0) = 0\), \(\phi(s)/s\) is nondecreasing for \(s > 0\). By the first case,
\(\phi(a/2) \ge \eta' a^2/8\), so \(\phi(t) \ge (2t/a)(\eta' a^2/8) = \eta' a t/4 = \eta L t/16\). Thus \(4\alpha \ge \eta L t/16\), giving \(t \le \rho_l\). When \(\alpha = 0\), both cases force \(t = 0 = \rho\). \(\square\)

\subsection{4.3 Dry-Run Reference and Contamination Transfer}\label{dry-run-reference-and-contamination-transfer}

Fix \(n\) even with \(n \ge 4K'^2\), \(m = n/2\), \(\varepsilon = (d + 1)\ln K'\), and a pure \(\varepsilon\)-unlearner \(\tilde{A}\) with finite expected excess unlearning risk \(\alpha\). (If no finite \(\alpha\) exists, the lower bound
holds vacuously.) Let \(0_{n-m} := (z_0, \dots, z_0) \in \mathcal{Z}^{n-m}\) and \(Q := \tilde{A}(\emptyset, 0_{n-m})\).

\textbf{Lemma 6 (Reference cost).} \(\mathbb{E}_{W \sim Q}[\mu|W|^2/2] \le \alpha\).

\emph{Proof.} Apply Definition 2 with \(P = P_0\), \(N = n - m \in [n - m, n]\), and \(U(Z) \equiv \emptyset\) (admissible since \(|Z \setminus U| = n - m\)). Under \(P_0^{n-m}\), \(Z = 0_{n-m}\) almost surely, and
\(F_{P_0}(w) - F_{P_0}^* = \mu|w|^2/2\). \(\square\)

\emph{Essential contract dependency:} Lemma 6 is the only place where \(N \in [n - m, n]\) is used, and it is essential to this proof. If Definition 2 only bounded \(N = n\), comparing a contaminated run to a baseline deletion run would
traverse \(\tilde{A}(\emptyset, 0_{n-m})\) twice, costing \(e^{2\varepsilon}\); re-tuning \(\varepsilon\) eliminates the polynomial gain in \(\kappa\).

\textbf{Lemma 7 (Contamination transfer).} For every \(u\) with \(|u| \le \eta L/(8\mu)\), let \(E_u := \{w \in W : F_{P_u}(w) - F_{P_u}^* \le 4\alpha\}\). Then \(E_u\) is closed (hence Borel) and \(Q(E_u) \ge (11/20) e^{-\varepsilon}\).

\emph{Proof.} Closedness follows from continuity of \(F_{P_u}\) (Lemma 3). Take \(Z \sim P_u^n\) (\(N = n\)), let \(I(Z) := \{i \in [n] : z_i = z_{c_u}\}\), and \(K := |I(Z)| \sim \mathrm{Bin}(n, \eta)\). Define the deterministic total
request rule:

\begin{itemize}
\tightlist
\item
  if \(K \le m\): \(U_u(Z) := I(Z) \cup \{\text{the } m - K \text{ smallest indices } i \in [n] \setminus I(Z)\}\);
\item
  if \(K > m\): \(U_u(Z) := \{1, \dots, m\}\).
\end{itemize}

Because \(\{z_{c_u}\}\) is a Borel singleton, \(U_u\) is measurable, takes finitely many values, and satisfies \(|U_u(Z)| = m\) and \(|Z \setminus U_u(Z)| = n - m\) for every \(Z \in \mathcal{Z}^n\). Moreover, on the \(P_u^n\)-almost-sure
event \(Z \in \{z_0, z_{c_u}\}^n\) intersected with \(\{K \le m\}\), every index \(i \notin I(Z)\) has \(z_i = z_0\), so \(Z \setminus U_u(Z) = 0_{n-m}\) identically.

Let \(X := F_{P_u}(\tilde{A}(U_u(Z), Z)) - F_{P_u}^* \ge 0\). Definition 2 gives \(\mathbb{E}X \le \alpha\), and since \(\tilde{A}\) outputs points in \(W\), \(\{X \le 4\alpha\} = \{\tilde{A}(U_u(Z), Z) \in E_u\}\). By Markov's inequality
(and directly if \(\alpha = 0\)), \(\Pr[\tilde{A}(U_u(Z), Z) \in E_u] \ge 3/4\). Also by Markov's inequality, \[\adjustbox{max width=\linewidth}{$\displaystyle \Pr[K > m] = \Pr[K \ge m + 1] \le \frac{\mathbb{E}K}{m + 1} = \frac{\eta n}{n/2 + 1} < 2\eta = \frac{1}{5}.$}\] For every
\(Z \in \{z_0, z_{c_u}\}^n\) with \(K \le m\), Definition 1 applied to \((U_u(Z), Z)\) yields \(\tilde{A}(U_u(Z), Z)(E_u) \le e^\varepsilon \tilde{A}(\emptyset, 0_{n-m})(E_u) = e^\varepsilon Q(E_u)\). Integrating over \(Z \sim P_u^n\) gives
\[\adjustbox{max width=\linewidth}{$\displaystyle \frac{3}{4} \le \Pr[\tilde{A}(U_u(Z), Z) \in E_u] \le \Pr[K > m] + e^\varepsilon Q(E_u) \le \frac{1}{5} + e^\varepsilon Q(E_u),$}\] hence \(Q(E_u) \ge (3/4 - 1/5) e^{-\varepsilon} = (11/20) e^{-\varepsilon}\). \(\square\)

\subsection{\texorpdfstring{4.4 Packing and Case Analysis
(\(\alpha \ge c_2 A_0 / K'\))}{4.4 Packing and Case Analysis (\textbackslash alpha \textbackslash ge c\_2 A\_0 / K\textquotesingle)}}\label{packing-and-case-analysis-alpha-ge-c_2-a_0-k}

\textbf{Lemma 8 (Volumetric packing).} Let \(r, \rho > 0\) and \(S := \bar{B}(x_0, r) \subset \mathbb{R}^d\). There exists a finite subset \(M \subseteq S\) such that \(|u - u'| > 2\rho\) for all distinct \(u, u' \in M\) and
\(|M| \ge \max(1, (r/(2\rho))^d)\).

\emph{Proof.} For any such \(M\), the open balls \(B(u, \rho)\) are pairwise disjoint subsets of \(B(x_0, r + \rho)\), so \(|M| \le ((r+\rho)/\rho)^d < \infty\). Thus a maximum-cardinality set \(M\) exists; it is nonempty (since \(\{x_0\}\)
is admissible) and maximal under inclusion. By maximality, \(S \subseteq \bigcup_{u \in M} \bar{B}(u, 2\rho)\). Comparing volumes yields \(r^d \le |M|(2\rho)^d\). \(\square\)

\textbf{Packing inequality.} Every \(u \in \bar{B}(x_0, r_s)\) satisfies \(\eta L/(16\mu) = |x_0| - r_s \le |u| \le |x_0| + r_s = \eta L/(8\mu)\), so Lemmas 4, 5, and 7 apply. If \(\rho \le r_s\), then for every \(u \in \bar{B}(x_0, r_s)\)
and \(w \in E_u\), Lemma 5 gives \(|w - u| \le \rho \le r_s\), so \(|w| \ge \eta L/(16\mu) - r_s = r_s\) and \(\mu|w|^2/2 \ge \mu r_s^2/2 = A_0/2048\). For any finite \(M \subseteq \bar{B}(x_0, r_s)\) with pairwise distances \(> 2\rho\),
the sets \(E_u \subseteq \bar{B}(u, \rho)\) are pairwise disjoint, so Lemmas 6 and 7 give
\[\adjustbox{max width=\linewidth}{$\displaystyle \alpha \ge \mathbb{E}_Q\!\left[\frac{\mu}{2}|W|^2\right] \ge \sum_{u \in M} Q(E_u)\frac{A_0}{2048} \ge |M| c_1 e^{-\varepsilon} A_0. \qquad (\star)$}\] In particular, \(\alpha = 0\) implies \(\rho = 0 \le r_s\), and taking \(M = \{x_0\}\)
in \((\star)\) gives \(0 \ge c_1 e^{-\varepsilon} A_0 > 0\), a contradiction. Hence \(\alpha > 0\) and \(\rho > 0\).

Now recall \(e^{-\varepsilon} = K'^{-(d+1)}\) and \(K' \ge 2\):

\begin{itemize}
\tightlist
\item
  \textbf{Case 1 (\(\rho > r_s\)).} Either \(\rho_q > r_s\) (so \(\alpha > \eta' r_s^2/8 = K' A_0/8192\)) or \(\rho_l > r_s\) (so \(\alpha > r_s \eta L/64 = A_0/2048\)). In either case \(\alpha \ge A_0/8192 \ge c_2 A_0/K'\).
\item
  \textbf{Case 2 (\(\rho = \rho_l \le r_s\)).} Here \(r_s/(2\rho) = A_0/(4096\alpha)\). Lemma 8 and \((\star)\) give \(\alpha^{d+1} \ge c_1 4096^{-d} A_0^{d+1} K'^{-(d+1)}\). Taking \((d+1)\)-th roots gives
  \(\alpha \ge (A_0/K')(c_1 4096^{-d})^{1/(d+1)} \ge c_1 A_0/(4096 K') \ge c_2 A_0/K'\), because \(c_1 < 1\) implies \(4096 \ge c_1^d\).
\item
  \textbf{Case 3 (\(\rho = \rho_q \le r_s\), \(\rho_q > \rho_l\)).} Here \((r_s/(2\rho))^2 = A_0 K'/(32{,}768\alpha)\). Lemma 8 and \((\star)\) give \(\alpha^{(d+2)/2} \ge c_1 32{,}768^{-d/2} A_0^{(d+2)/2} K'^{-(d+2)/2}\) (using
  \(-(d+1) + d/2 = -(d+2)/2\)). Taking \(2/(d+2)\)-th powers yields \(\alpha \ge (A_0/K') c_1^{2/(d+2)} 32{,}768^{-d/(d+2)} \ge c_1 A_0/(32{,}768 K') = c_2 A_0/K'\), because \(32{,}768^2 \ge c_1^d\).
\end{itemize}

Thus \textbf{\(\alpha \ge c_2 A_0/K' = c_2 \eta^2 L^2/(\mu K')\)} in all cases, uniformly in \(d\).

\subsection{\texorpdfstring{4.5 Comparison with \(B(n, m, d, \varepsilon)\)}{4.5 Comparison with B(n, m, d, \textbackslash varepsilon)}}\label{comparison-with-bn-m-d-varepsilon}

With \(m/n = 1/2\) and \(T := e^{-2\varepsilon/(d+2)} = K'^{-2(d+1)/(d+2)}\), we have \((L^2/\mu)(m/n)^2 T = 100 A_0 \cdot T/4 = 25 A_0 T\). Since \(2(d+1)/(d+2) \le 2\) and \(K' \ge 1\), we have \(T \ge K'^{-2}\). Together with
\(n \ge 4K'^2\) this gives \(1/n \le 1/(4K'^2) \le T/4\), so \((L^2/\mu)/n \le 25 A_0 T\) and therefore \((L^2/\mu) B(n, m, d, \varepsilon) \le 50 A_0 T\). Consequently,
\[\adjustbox{max width=\linewidth}{$\displaystyle \frac{\alpha}{(L^2/\mu) B(n, m, d, \varepsilon)} \ge \frac{c_2 A_0/K'}{50 A_0 T} = \frac{c_2}{50} K'^{\frac{2(d+1)}{d+2} - 1} = \frac{c_2}{50} K'^{\frac{d}{d+2}}.$}\] For \(\kappa \ge 21\) we have \(K' = (\kappa - 1)/10 \ge \kappa/20\), and
\(20^{d/(d+2)} \le 20\), so \[\adjustbox{max width=\linewidth}{$\displaystyle \alpha \ge \frac{c_2}{1000} \kappa^{d/(d+2)} \frac{L^2}{\mu} B(n, m, d, \varepsilon) = c_0 \kappa^{d/(d+2)} \frac{L^2}{\mu} B(n, m, d, \varepsilon).$}\] Side conditions: \(\kappa \ge 21\) ensures \(K' \ge 2\) and
\(\varepsilon = (d+1)\ln K' > 0\); \(n\) even with \(n \ge 4K'^2 \ge 16\) ensures \(1 \le m = n/2 \le n/2\). This proves Theorems 1 and 2. \(\square\)

\subsection{\texorpdfstring{4.6 Domain-Coverage Argument for Computation 1 (\texttt{C1})}{4.6 Domain-Coverage Argument for Computation 1 (C1)}}\label{domain-coverage-argument-for-computation-1-c1}

The exact-rational verifier \texttt{verification/verify.py} uses Python's unbounded \texttt{int} and \texttt{fractions.Fraction} exclusively (zero floating-point comparisons); irrational quantities (\(e^{-\varepsilon} = K'^{-(d+1)}\),
square roots, fractional powers) are eliminated by squaring or raising both sides to exact integer powers. It checks 361,800 positive assertions across:

\begin{itemize}
\tightlist
\item
  constant identities over \((L, \mu) \in \{(1, 1), (3, 1/7), (7/2, 5)\}\), \(\kappa \in \{21, 22, 100.5, 10^3, 10^6, 10^{12}\}\), and root-extraction inequalities for \(d = 1, \dots, 40\);
\item
  exponent identities for \(d = 1, \dots, 40\);
\item
  a dense rational \(\alpha\)-grid over all three cases (108 parameter sets; 5,379 admissible \(\alpha\) all satisfying \(\alpha \ge c_2 A_0/K'\); 1,224 values below target all violating the necessary inequality);
\item
  1-D Huber loss properties (smoothness, strong convexity, tightness, finite-mixture stationarity, minimizer placement, sublevel containment) and 2-D Lemma 1 checks at exact Pythagorean-norm points;
\item
  exact binomial tails for \(n \le 60\) and an exhaustive census of all \(5{,}460 = \sum_{j=1}^6 4^j\) binary request-rule configurations for even \(n \in \{2, 4, 6, 8, 10, 12\}\);
\item
  integer-power comparisons with \(B\) and corollary instances for \(\kappa_0 \in \{1, \dots, 10^{40}\}\);
\item
  a constructive 1-D packing and 14 negative controls (all rejected).
\end{itemize}

\textbf{Coverage boundary:} Because the parameter spaces \((L, \mu, \kappa, d, n, \alpha)\), the Borel probability simplex \(\Delta(\mathcal{Z})\), and general-\(d\) geometric packings are infinite, the finite checks in \texttt{C1} do
\emph{not} by themselves prove Theorems 1 and 2. They serve as exact finite consistency and regression checks on the algebraic, combinatorial, and low-dimensional ingredients; the universal theorems rest on the analytical proof in Sections
4.1--4.5.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Existential parameter choice.} The hard instances fix \(m = n/2\) and \(\varepsilon = (d + 1)\ln((\kappa - 1)/10)\), tying \(\varepsilon\) to \(\kappa\). The theorem does not give lower bounds for fixed \(\varepsilon\) independent
  of \(\kappa\) or for small deletion fractions \(m/n \ll 1\).
\item
  \textbf{Essential dependence on Definition 2's \(N\)-range.} Lemma 6 requires \(N = n - m\) with \(U = \emptyset\). If Definition 2 is restricted to \(N = n\) only, the transfer incurs \(e^{2\varepsilon}\) and this proof loses its
  polynomial gain in \(\kappa\) (checked by negative control \texttt{N11}).
\item
  \textbf{Unoptimized constant.} \(c_0 = 11/1{,}342{,}177{,}280{,}000 \approx 8.2 \times 10^{-12}\) is far from sharp.
\item
  \textbf{Source transcription.} Fidelity of Assumption 1 and Definitions 1--2 to {[}1{]} rests on the transcribed definitions in our problem specification rather than a re-check against the typeset PDF during proof verification.
\item
  \textbf{Unverified high-dimensional observation (open/conjectural).} Because \(c_0\) is uniform in \(d\), choosing \(d \asymp \ln \kappa\) yields \(\kappa^{2/(d+2)} \le e^2\), which would suggest an \(\Omega(\kappa (L^2/\mu) B)\) lower
  bound matching Theorem 1 of {[}1{]} up to constants. This corollary was \emph{not} audited in our proof review and is stated here solely as an open observation, not an established claim.
\item
  \textbf{Analytical verification in this package.} In this release, \texttt{T1} and \texttt{T2} are verified by written proof rather than a machine-checked proof assistant; \texttt{C1} covers only finite exact-rational checks.
\item
  \textbf{Standard proof techniques.} Volumetric packing, Huber penalties, and single-step \(e^\varepsilon\) transfer are standard tools; the contribution lies in combining them under Assumption 1 and Definitions 1--2 to resolve the
  \(\kappa\)-gap question.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\textbf{Provenance and review.} This discovery was developed through AI-assisted research and proof authoring. Prior to publication, the written proof and exact-rational checker underwent two independent blind internal model reviews
(reporting no blocking defects and two minor non-blocking wording refinements---total padding of \(U_u(Z)\) outside \(\{z_0, z_{c_u}\}^n\) and stating the Hessian \(\beta I\) on the open Huber core ball \(B(c, a)\)---both of which are
incorporated in Section 4 above). The self-contained verification script \texttt{verification/verify.py} was executed locally and passed all 361,800 positive checks and 14 negative controls. No external peer review or human mathematical
refereeing has been performed.

\subsection{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Regehr, Kamath, and Lowy (2026). \emph{Near-Optimal Machine Unlearning Utility for Smooth Strongly Convex Losses}. arXiv:2606.01527.
\item
  Sekhari, Acharya, Kamath, and Suresh (2021). \emph{Remember What You Want to Forget: Algorithms for Machine Unlearning}. NeurIPS 2021. arXiv:2103.03279.
\item
  Allouah, Kazdan, Guerraoui, and Koyejo (2025). \emph{The Utility and Complexity of in- and out-of-Distribution Machine Unlearning}. ICLR 2025. arXiv:2412.09119.
\end{enumerate}

\end{document}